\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An improved lower bound on the size of sorting networks},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\lgx}{\log_2}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bits}{\{0,1\}}

\title{An improved lower bound on the size of sorting networks}
\author{}
\date{\vspace{-1.5em}December 2026}

\newcommand{\lo}{P^-}
\newcommand{\hi}{P^+}
\newcommand{\book}{\mathcal B}
\newcommand{\cred}{\pi}

\newcommand{\tri}{\{H,T,R\}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\maketitle

\begin{abstract}
Every sorting network on $n$ inputs uses at least
$1.4225\,n\lgx n-O(n)$ comparators. We construct a binary input on
which at least $1.42260\,n-O(n/(\ln n)^{1/3})$ gates compare unlike bits.
When an output is left undecided, we can look ahead to the gate that
will constrain it. A graph of these future contacts allows several
promises to use one random bit. A second coordination step limits the
probability of a union of two guards. We give finite rules that work
even if the other input at a gate already depends on those bits.
An exact integer calculation verifies the local inequalities.
A separate Lean proof gives the size bound with linear remainder.
\end{abstract}

\section{Introduction}

In a sorting network each comparison must be scheduled before any
values are known. How much does this cost? There are at least
$\lgx(n!)$ comparisons by counting permutations. On the other hand,
Ajtai, Koml\'os and Szemer\'edi~\cite{AKS} showed in 1983 that
$O(n\lgx n)$ suffice. We study the constant in this gap.

On wires $1,\ldots,n$ a gate $(i,j)$, $i<j$, sends the smaller value to
$i$ and the larger to $j$. A network is a finite list of such gates.
It sorts if every input from a totally ordered set gives nondecreasing
outputs. Equivalently it suffices to sort binary inputs, since
thresholding commutes with a gate and can separate the values in any
inversion. Denote the minimum length of a sorter by $S(n)$, with no
restriction on depth.

\begin{theorem}\label{th:main}
There is an absolute constant $C$ such that for every $n\ge1$,
\[
                 S(n)\ge \frac{569}{400}\,n\lgx n-Cn.
\]
More precisely, as $n\to\infty$,
$S(n)\ge1.42260\,n\lgx n-O(n(\ln n)^{2/3})$.
\end{theorem}

Kahal\'e, Leighton, Ma, Plaxton, Suel and Szemer\'edi~\cite{KL}
showed in 1995 how to use a single binary input with many comparisons
of unlike bits. Their potential function argument gave a coefficient
of $1.12$. Using a quartic potential, Sergeev~\cite[Cor.~3.13]{Ser}
improved this to $25/22$. He also noted that a degree-six polynomial
gives a coefficient exceeding $1.215$~\cite[p.~49]{Ser}.

In December 2026 Totomanov~\cite{Tot} obtained $1.4$ by deferring the
choices of some comparator outputs. In that method a promised bit is
only required to dominate an already specified bit, called its guard,
or to satisfy the reflected constraint. One can choose it much later.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Lower bound & Coefficient of $n\lgx n$ & Subtracted error\\
\midrule
Counting & 1 & $O(n)$\\
Kahal\'e et al.\ (1995) & 1.12 & $o(n\lgx n)$\\
Sergeev (2025) & $25/22\approx 1.1364$ & $o(n\lgx n)$\\
Totomanov (2026) & 1.4 & $O(n)$\\
Theorem~\ref{th:main} & 1.4225 & $O(n)$\\
\bottomrule
\end{tabular}
\end{center}

Consider two high outputs that will be compared with each other.
If both guards equal one, the smaller output must be one. If either
guard equals one, the larger must be one. It helps to make the guards
overlap, but each guard is also constrained by the gate that created it.
We decide in advance which promises will meet. Some of them can share
one fair bit down a path. We cut long paths so that a change in the
law of one bit has bounded cost. A further link between two paths
provides a second saving. The new rules also allow a promise with an
arbitrary guard to survive a second comparison. These changes avoid
the particular restrictions behind the ceiling in \cite[Sec.~8]{Tot}.

\subsection{Proof roadmap}

For a binary word $x$ let $c(N,x)$ be the number of gates of $N$ whose
two entering bits differ, in either order. Our main step is the following.

\begin{theorem}\label{th:pass}
Put $V=7113/5000=1.42260$. For every sorter $N$ on $n\ge2$ wires
there exists a word $x\in\bits^n$ with
\[
                c(N,x)\ge Vn-O\bigl(n(\ln n)^{-1/3}\bigr).
\]
The implicit constant is uniform in $N$. This holds also for gates
with either assignment of the minimum port and for fixed permutations
between gates.
\end{theorem}

We first derive Theorem~\ref{th:main} from this statement. Sections
\ref{sec:ledger}--\ref{sec:plan} describe how to account for a partial
run and plan the shared bits. Section~\ref{sec:response} handles the
resulting dependencies. Sections~\ref{sec:rules}--\ref{sec:number}
give all local rules and the finite verification. Sections
\ref{sec:conc}--\ref{sec:assemble} turn them into one input by a
small change of the product measure. The accounting framework, the
basic potential and the concentration method follow Totomanov.
We include the arguments since the new rules use the same coordinate
at several, possibly widely separated, gates.

\begin{proof}[Proof of Theorem~\ref{th:main} given Theorem~\ref{th:pass}]
Give every key $m=\lfloor\lgx n\rfloor$ bits. Fix them successively
from most to least significant. After $j$ bits, distinct prefixes
have fixed routing at each comparison between them. A gate between
equal prefixes gives that prefix at both exits. Thus, even before any
suffix is chosen, each wire at each stage has a known prefix.
Contract the distinct-prefix gates along their fixed routes. For
each prefix, the remaining gates on its keys form a sorting network
in the generality of Theorem~\ref{th:pass}. Indeed the full output is
sorted for every choice of suffixes, including those with just the
next bit variable. Within each group choose that bit using the theorem.
A disagreement charges a gate only at the first bit that separates
its two keys. Once separated, the keys have different prefixes in
all subsequent rounds.

Let $v=569/400$. Since $V-v=1/10000$, a fixed $n_0$ suffices to
guarantee $v$ disagreements per key in groups of size at least $n_0$.
The others contain at most $n_0 2^j$ keys at stage $j$. Hence
\[
 |N|\ \ge\ v\bigl(mn-n_0(2^m-1)\bigr)
       \ \ge\ vn\lgx n-v(1+n_0)n .
\]
For the other estimate put $r=m-j$. Groups smaller than $2^{r/2}$
contain at most $n2^{-r/2}$ keys in all. On larger groups the sum
of the errors is $O(nr^{-1/3})$. Sum over $1\le r\le m$.
\end{proof}

\section{A run with undecided outputs}\label{sec:ledger}

The random choices are independent coordinates on finite ordered
sets. Their specified distributions constitute the \emph{nominal law}.
A threshold $T_b$ is one on an upper segment of nominal probability
$b$. Thresholds on one coordinate are nested in the order of their
subscripts. A fresh coordinate has not been used in any earlier bit
function or reserved for any other purpose. We will need only a
fixed finite set of thresholds.

All settled bits and guards will be increasing functions of the
coordinates, meaning nondecreasing in each. Under any product law
two such bits with means $p,q$ have joint probability $r$ in
\begin{equation}\label{eq:assoc}
                       pq\le r\le\min(p,q).
\end{equation}
For one coordinate, twice the covariance is the expectation of the
product of the two differences on independent copies. This is
nonnegative. For several coordinates condition on the last one and
apply induction to the conditional covariance and the one-coordinate
result to the conditional means.

Use a nonnegative concave polygon $h$ on $[0,1]$, symmetric about
$1/2$, zero at the endpoints, with slopes of magnitude at most 64.
In the range \eqref{eq:assoc} it satisfies
\begin{equation}\label{eq:pool}
 h(p)+h(q)\le p+q-2r+h(r)+h(p+q-r).
\end{equation}
Section~\ref{sec:number} specifies and verifies this polygon.
A settled bit of probability $p$ has credit $h(p)$ and belongs to
the \emph{pool}. Thus \eqref{eq:pool} pays for comparing any two
settled bits, since the two output probabilities are $r,p+q-r$.

\subsection{The invariant}

A wire may instead be a fresh, untouched input $F$, one endpoint of
an ordered pair $P=(l,u)$ with $l\le u$, or a promise. The pair
endpoints are denoted by $\lo,\hi$. A high promise of degree $d$ has
a bit $z$ still to be chosen subject to $z\ge J$, with $J$ its guard.
It has an unbooked amount $U=dz$. The low version requires $z\le J$
and has $U=d(1-z)$. Reflect any rule by complementing bits, reversing
all coordinate orders, and interchanging minimum and maximum.
Apply the rule in this presentation, then return to physical order.
Increasing bits stay increasing. All biases and credits for low
promises below are specified in the high presentation. A fresh input
has $U=0$ and credit $V$. A pair has $U=u-l$ and total credit $2V$.
Settled bits have $U=0$.

At a gate consuming bits $a,b$ record
\begin{equation}\label{eq:book}
          \book=|a-b|+\sum_{\rm old} U-\sum_{\rm new} U .
\end{equation}
Include the partner of any pair touched by the gate, even though
this partner is on a third or fourth wire. All unmentioned wires
pass through unchanged. When a pair meets itself, just route it in
order and record zero, discarding its nonnegative disagreement.

\begin{lemma}[Simultaneous extension]\label{le:ext}
Suppose each rule takes every legal joint assignment at the new
boundary back to a legal assignment at the old boundary giving the
prescribed new one. Suppose also that \eqref{eq:book} is independent
of all choices still open, with the stated exception for pair routing.
For each seed vector and every legal assignment at any boundary
there is a single input realizing that assignment, with disagreement
count so far at least the sum of the bookings plus the current sum
of the $U$'s.
\end{lemma}

\begin{proof}
The initial boundary is completely free. Given an assignment after
one more gate, use the local extension, then the induction hypothesis
on that entire old boundary. Adding the actual disagreement gives
the assertion by \eqref{eq:book}. At a pair routing the sum of the
$U$'s is unchanged. This proof allows the earlier input values to be
nonmonotone functions of the seeds.
\end{proof}

Write $\cred$ for credit. Our numerical requirement for ordinary gates is
\begin{equation}\label{eq:credit}
            \E\book+\sum_{\rm new}\cred\ \ge\ \sum_{\rm old}\cred .
\end{equation}
For this local test the finitely many designated coordinates of the
rule have their nominal laws. Other coordinates have arbitrary
independent laws. The later change of measure will use one common
law to add up the inequalities.

\subsection{Prices of promises}\label{sec:prices}

The five \emph{simple} types use the table below. Here $p$ is the
nominal probability of the guard in its high presentation.
The last three columns specify choices at settlement.
\begin{center}
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
Type & $d$ & $p$ & $\cred$ & $t$ & $\alpha$ & $\beta$\\
\midrule
$H$ & 1 & .467 & 1.92271 & .750 & .256 & .475\\
$T$ & 1 & .533 & 1.92255 & .767 & --- & ---\\
$R$ & 1 & .533 & 1.89200 & .767 & .284 & .378\\
$C$ & 2 & .533 & 2.58310 & .832 & .256 & .558\\
$K$ & 3 & .750 & 3.33548 & .900 & .270 & .420\\
\bottomrule
\end{tabular}
\end{center}
All terminating decimals are exact. Write $g=.467$ and $s=.533=1-g$.
A simple guard uses at most three designated bits. Three further
types have variable credits.

\head{Arbitrary guard $A$.}
This has degree one. For guard probability $p$ use
\[
 G(p)=\tfrac12(1+V+h(p))+\sigma(p),\qquad
               \sigma(1-p)=-\sigma(p).
\]
Interpolate linearly between the values of $10^5\sigma(i/40)$ for
$i=0,\ldots,20$ in row order,
\[
\begin{array}{rrrrrrr}
21151&19702&18560&17491&16451&15426&14406\\
13387&12366&11341&10312&9276&8235&7190\\
6136&5079&4016&2951&1883&813&0 .
\end{array}
\]

\head{Conditional guard $X$.}
This has degree one. It stores an earlier bit of probability $p$.
The credit is $D(x)$ for $x=.45+.13p$. Interpolate $10^5D$ linearly
at $.45,.46,\ldots,.58$ with successive values
\[
\begin{array}{rrrrrrr}
190761&191359&191453&191422&191282&191044&190718\\
190309&189825&189272&188652&187971&187231&186435 .
\end{array}
\]
This definition uses the older bit even under a changed law.

\head{Promoted guard $W$.}
This has degree two. For guard probability $x$ use
\begin{equation}\label{eq:priceW}
 Q(x)=G\left(\frac{(x-s)_+}{g}\right)
         +\max\{2V+1-\cred_H,\cred_H\}-h(s),
\end{equation}
where $a_+=\max(a,0)$. Under the local law $x\ge s$.
All the variable credit functions are bounded and Lipschitz on their
domains.

\section{Planning the shared bits}\label{sec:plan}

Make a pass through the list with just types, using the following
rules and their reflections. Partners are included whenever
a pair is consumed. Unless stated otherwise, all new wires are settled.
In every rule retaining a promise at the gate, put a high promise at
the maximum port and a low promise at the minimum port.
Write $D_1$ for any one of $\tri$.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Contact & Unsettled wires after the gate\\
\midrule
$F,F$ & the ordered pair $P$\\
$F$, pool & a low and a high $A$\\
$\lo,F$ & low $C$ and high $R$ on the partner\\
$\lo,\lo$ from distinct pairs & low $C$ and a high $H$ on each partner\\
$\lo$, pool & provisional high on the partner\\
$D_1,\hi$ & high $C$ and low $H$ on the partner\\
$A,\hi$ & high $W$ and low $H$ on the partner\\
$C,K$ or $W$ with $\hi$ & low $H$ on the partner\\
$D_1,D_1$ & high $C$\\
$A,D_1$ & high $W$\\
$C,C$ & high $K$\\
\bottomrule
\end{tabular}
\end{center}
Here unqualified promises entering a contact are high. Route a pair
meeting itself as before. Label a provisional promise $X$ if its
first subsequent contact is with the pool, and $T$ otherwise, including
if there is no contact. For planning purposes treat it as a $D_1$
until that contact. This is consistent because both labels settle on
a pool contact. Consequently $T$ never meets the pool and $X$ meets
only the pool. The entire plan depends just on the given list.

\subsection{Paths and cuts}

Take one vertex for each occurrence of $H,T,R$ in either polarity,
from creation to consumption or termination. Join
\begin{enumerate}
\item the two $H$'s born together,
\item a $D_1$ consumed with $\hi$ to the $H$ then born, and
\item two $D_1$'s consumed together with the same polarity.
\end{enumerate}
Include the reflected instances. Each occurrence has at most one
edge from birth and one from consumption. The graph consists of paths,
cycles and isolated vertices, allowing parallel edges. There are at
most $n/2$ vertices. Each comes from the consumption of a pair, and
there is at most one vertex per consumed pair.

Contract the disjoint edges of the first kind. In each resulting path
or cycle take consecutive pieces of at most
$L=\lceil1+\ln n\rceil$ contracted vertices. Leave a small cycle whole.
For a component of size $a>L$ at most $\lceil a/L\rceil\le2a/L$
edges are cut. Expand the pieces. Each has at most $2L$ vertices and
there are $O(n/L)$ cuts in all. Assign one independent fair bit to
each piece. The shared bit is a \emph{physical} coordinate. In a high
presentation it is the base $B$ of that piece, and in a reflected
presentation the base is its complement. This avoids any sign
condition around cycles.

\newpage
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 pt/.style={circle,draw,inner sep=2.2pt,minimum width=6.5mm},
 edge/.style={line width=.55pt}]
 \draw[rounded corners,fill=black!4,draw=black!45] (-.64,-.59) rectangle (3.66,.59);
 \draw[rounded corners,fill=black!4,draw=black!45] (4.93,-.59) rectangle (9.24,.59);
 \node[pt] (a) at (0,0) {$H$};
 \node[pt] (b) at (1.5,0) {$H$};
 \node[pt] (c) at (3,0) {$H$};
 \node[pt] (d) at (5.6,0) {$H$};
 \node[pt] (e) at (7.1,0) {$H$};
 \node[pt] (f) at (8.6,0) {$R$};
 \draw[edge,double,double distance=1.55pt] (a)--(b);
 \draw[edge,-{Stealth}] (b)--(c);
 \draw[edge,dashed] (c)--node[above]{cut}(d);
 \draw[edge,double,double distance=1.55pt] (d)--(e);
 \draw[edge] (e)--(f);
 \node at (1.5,-.92) {base $B_1$};
 \node at (7.1,-.92) {base $B_2$};
\end{tikzpicture}
\caption{The three kinds of edges. A double edge denotes common birth,
an arrow denotes a transfer, and a plain edge denotes common
consumption. The cut is at a common consumption. Polarities are omitted.}
\label{fig:path}
\end{figure}

\head{Exceptional gates.}
At a cut of the third kind, give both inputs value one and retain a
marked $C$ forced to one. At a cut of the second kind, choose $u$ as
specified below for a transfer without a normal $C$, keep $l\le u$
as a low $H$, and set the old high to one, retaining a marked $C$
forced to one. Marked promises have zero credit. At a $C,C$ contact
with a mark use two ones and retain a marked $K$ forced to one.
For a marked high against $\hi$, take the same transfer without a
normal $C$, using one for the high. In all other marked contacts settle
everything, using one for highs, zero for lows, an ordered constant
pair for any pair, a constant on a fresh wire and the actual bit on
a pool wire. Reflect these prescriptions as usual. These assignments
are legal for every choice of the retained partner, give increasing
settled bits and make the booking independent of that choice. Each
cut costs at most three exceptions, since a mark can pass from $C$
to $K$ only. Each loss in \eqref{eq:credit} is bounded by an absolute
constant. No change to the type plan is needed.

\subsection{A second link}

The base of a normal $C$ born from $\lo,F$ is that of the accompanying
$R$. For $\lo,\lo$ it is that of the two new $H$'s. In these cases
$C$ is low, so its base in the reflected presentation is the complement
of the one used for those highs. At either uncut contact producing
a high $C$ from $D_1$ use the common piece of the edge.

Give each normal $C$ a guard $J$ containing its base, of probability
$s$ in its own high presentation. When two such promises of the same
polarity will meet and have distinct pieces, set
\begin{equation}\label{eq:links}
 J_1=B_1\lor(B_2\land E),\qquad J_2=B_2\lor(B_1\land E),
                \qquad \Pr(E=1)=.132 .
\end{equation}
Here $E$ is independent and used for this link. Each marginal is
$.5+.132/4=s$, but the union is $B_1\lor B_2$, of probability $.75$.
When the two pieces coincide, use a common $J=B\lor E'$ with
$\Pr(E'=1)=.066$. In all other cases use $B\lor E'$ with a separate
independent bit. Each $C$ can participate in only one link. Importantly,
\eqref{eq:links} uses the two \emph{bases}, so the definition needs
no recursion through other links.

Complete the assignments as follows.
\begin{itemize}
\item In high presentation $H$ has a guard of probability $g$ contained
in its base. At a common birth of two $H$'s take for both the physical
upper bound of the low $C$, namely the complement of its reflected
guard. At a transfer through $\hi$ producing a normal $C$, let $u$
equal that $C$'s guard. In a transfer without a normal $C$, let
$u=B\lor E'$ on the new piece in the orientation of the transfer,
with a new independent bit of bias $.066$. The partner becomes a
low $H$ with $l\le u$. Its own guard after reflection is $1-u$.
\item A high $T$ or $R$ that will produce a normal high $C$ uses
exactly that future guard. Otherwise it uses $B\lor E'$ with a new
independent $.066$ bit. These guards have bias $s$ and contain the
base. The assignments for $R$ are compatible with a simultaneous
birth of a low $C$ because its physical bound is at most the base.
\item When two normal $C$'s give $K$, its guard is their union
augmented to probability $.75$. In \eqref{eq:links} no augmentation
is needed. In the common-piece case take the OR with an independent
bit of bias $(.75-s)/(1-s)$. Thus the guard of $K$ is an OR of at
most three independent bits.
\end{itemize}
These are simultaneous assignments from the plan. Only the designated
base and link bits, including the individual $E'$ bits, are available
in advance. Every other randomization is fresh when first specified.

\section{Conditioning on a guard}\label{sec:response}

At the birth of a promise its assigned bit may already affect another
wire. We need an increasing response to the other wire even under
this dependence.

\begin{lemma}\label{le:response}
Let $J$ be one of the simple guards, or an AND or OR of a bounded
number of independent nonconstant bits. Let $Y$ be any increasing bit.
On $J=0$ there is an increasing function $a$ with $Y\le a\le1$ and
\begin{equation}\label{eq:up}
                  \E[a\mid J=0]=\E[Y\mid J=1].
\end{equation}
On $J=1$ there is an increasing $a$ with $0\le a\le Y$ and
$\E[a\mid J=1]=\E[Y\mid J=0]$. Both identities hold with every
outside coordinate fixed, using nominal laws on the designated bits.
\end{lemma}

\begin{proof}
It suffices to prove the first assertion and its reflection. If the
zero region is the least atom, take the conditional mean on the one
region. If the one region is the greatest atom use the value of $Y$
there. These rules increase also in the outside coordinates.

For \eqref{eq:links} and its reflection the guards on three bits
$(b,c,e)$ are $b\lor(c\land e)$ and $b\land(c\lor e)$, with the first
two bits fair and the last of bias $.132$ and $.868$, respectively.
Here is the finite certificate for this case. Index the eight settings
lexicographically and write $\mu_i$ for their nominal masses. Write
$L_0,L_1$ for the zero and one regions and $d=\mu(L_1)$.
At fixed outside settings the truth table $y$ of $Y$ is one of the
20 increasing Boolean tables. The file \file{cert/responses.txt}
gives $f_y(i)$ in index order for $i\in L_0$, with each row prefixed
by a tag and the eight bits of $y$. Tag 1 is the outer OR and tag 0
the outer AND. The verifier enumerates all $2^8$ tables, checks
coverage and verifies over the rationals
\begin{align*}
 y_i&\le f_y(i)\le1 &&(i\in L_0),\\
 f_y(i)&\le f_y(j) &&(i\preceq j,\ i,j\in L_0),\\
 f_y(i)&\le f_{y'}(i) &&(y\le y'\text{ pointwise}),\\
 d\sum_{i\in L_0}\mu_i f_y(i)&=(1-d)\sum_{i\in L_1}\mu_i y_i .
\end{align*}
Here $\preceq$ denotes the coordinatewise order. The comparison of
different tables proves monotonicity in all outside coordinates.
Taking $a=f_y(i)$ proves \eqref{eq:up}. Complementing $Y$ and the
guard in reversed orders and subtracting the response from one gives
the other assertion.
\end{proof}

Put $p=\E Y$, $d=\E J$ and $r=\E[JY]$. For the downward response
$Ya=a$ on $J=1$, so $\E[JYa]=d(p-r)/(1-d)$. For the upward response,
$a=1$ on $J=0,Y=1$. Thus
\begin{equation}\label{eq:resp}
 \E[\ind_{\{J=Y=0\}}a]=(1-d)r/d-(p-r)=r/d-p .
\end{equation}
One frequent application will be the increasing bit
\begin{equation}\label{eq:lift}
 Z(J,Y)=
 \begin{cases}
  1 & J\lor Y=1,\\
  T_{da} & J=Y=0
 \end{cases}
 \qquad\text{with}\qquad
 \Pr(Z=1)=d+(1-d)p .
\end{equation}
Use a fresh threshold. The mean follows from \eqref{eq:resp},
including when $Y$ depends on all designated bits of $J$. Evaluating
$Y$ on other settings to obtain the response never changes its
actual value in the run.

For example, let $Y=J$. Using just the OR in \eqref{eq:lift} would
give mean $d$ instead of $2d-d^2$. Here $a=1$ throughout the zero
region, so the fresh threshold supplies exactly $d(1-d)$ additional
mass. This example illustrates why the response uses a table of
values at the other coordinate settings.

\section{The gate rules}\label{sec:rules}

We specify the extensions of Lemma~\ref{le:ext} and the quantities in
\eqref{eq:credit}. In formulas for a gate, $w,v$ denote the probabilities
of its smaller and larger outputs when settled. We use $t$ for the
probability assigned to a high input in some rules. Settled partners
are credited separately. A threshold used for several choices in
one rule is on a common fresh coordinate unless otherwise specified.
All reflections are implicit.

\subsection{Fresh inputs and pairs}

Two fresh inputs give a pair. They can later be set to $l,u$ in
order, so the booking is zero. Against a pool bit $Y$ a fresh input
gives two $A$ promises $l\le Y\le u$. For any such $l,u$, the old fresh
bit $l+u-Y$ is legal and gives both desired outputs. The booking is
$-1$ and $G(p)+G(1-p)=1+V+h(p)$ gives equality in \eqref{eq:credit}.

\head{Pair low and fresh.}
Set the fresh input equal to the assigned guard $J$ of the new $R$.
For any later choices, $l$ is bounded above by the physical bound of
the low $C$, hence by the base and then by $J$. The partner $u\ge J$
is the new $R$. The outputs are $l,J$. The booking is
\[
                  J-l+(u-l)-2(1-l)-u=J-2 .
\]

\head{Two distinct pairs.}
For two lows use the common physical bound $J$ of the new low $C$
as the second low. This bound, of probability $g$, is also the guard
of the two $H$ partners. The first low can be anything at most $J$.
The settled maximum is $J$ and the booking is $-2$. For a low
against a high take the two pairs to be
$(T_{.25},T_{.625})$ and $(T_{.375},T_{.75})$, respectively.
All four wires settle. The expected booking is $.375+.375+.5=1.25$.

\head{Pair low and pool, leaving $T$.}
Let $Y$ be the pool bit, $J$ the assigned guard on the upper partner,
$p=\E Y$ and $r=\E[JY]$. We must choose $l\le J$. Use the downward
response $a$ from Lemma~\ref{le:response} and take
\[
 l=0\ (J=0),\qquad l=T_{.525}\ (J=1,Y=0),\qquad
 l=T_{.700+.300a}\ (J=Y=1).
\]
The minimum is increasing because it can be one only on $J=Y=1$.
The maximum equals $Y\lor(J\land T_{.525})$. The booking is
$u-l+|l-Y|-u=Y-2\min(l,Y)$, so
\begin{equation}\label{eq:pT}
 w=.700r+.300\,\frac{s(p-r)}{1-s},\qquad
 v=p+.525(s-r),\qquad \E\book=p-2w .
\end{equation}

\head{Pair low and pool, leaving $X$.}
Use a private fresh coordinate to take $l=T_{.267+.313Y}$ and
$J=T_{.45+.13Y}$. Store $Y$ and this coordinate in the promise
$u\ge J$. We have $l\le J$ pointwise and
\[
 w=.58p,\qquad v=p+.267(1-p),\qquad \E\book=p-2w .
\]

\subsection{Settling a promise against the pool}

For a high promise of degree $d$ against a pool bit $B$ of probability
$q$, with both outputs settled, conservation of the two bits gives
\begin{equation}\label{eq:againstpool}
                \E\book=(d+1)v+(d-1)w-dq .
\end{equation}

\head{Conditional promise.}
At the next use of $X$, write $t=.45+.13Y$, $x=\E t$,
$r=\E[JB]$. Average $JB$ over the private coordinate, other
settings fixed, to obtain $b$. The earlier $Y$ is independent of
this coordinate by freshness at creation. The pool bit $B$ can
depend on it. Set $\delta=\E[tB]-xq$. By \eqref{eq:assoc} and
Cauchy--Schwarz applied to two bits,
$0\le\delta=.13\Cov(Y,B)\le.0325$.
Where $J=0,B=1$, raising the private coordinate to any setting with
$J=1$ keeps $B=1$, whence $b=t$. It follows that
\[
 \E[\ind_{\{J=B=0\}}b]
   =\E[(1-t)b]-\E[t\ind_{\{J=0,B=1\}}]=r-xq-\delta .
\]
At $J=1$ take the promised bit to be one. At $J=0$ use $T_{.410}$
if $B=1$ and $T_{.520b}$ otherwise. This is increasing since
$b$ increases in the outside coordinates and $.520\cdot.58<.410$.
Thus
\begin{equation}\label{eq:x}
 w=r+.410(q-r),\qquad v=x+q-r+.520(r-xq-\delta).
\end{equation}

\head{Simple promise.}
Write $p=\E J$ and $r=\E[JB]$. Use one at $J=1$. On $J=0$ use
$T_\beta$ if $B=1$ and $T_{\alpha a}$ otherwise, where $a$ is
the upward response to $B$ for $J$. This is increasing since
$\alpha\le\beta$. By \eqref{eq:resp},
\begin{equation}\label{eq:simplepool}
 w=r+\beta(q-r),\qquad v=p+q-r+\alpha(r/p-q).
\end{equation}
The missing table entry for $T$ is never needed.

\head{Arbitrary or promoted promise.}
With the same notation take the promised bit to be $J\lor T_\alpha$
at $B=0$ and $J\lor T_\beta$ at $B=1$. For $A$ use
$(\alpha,\beta)=(.27496,.41630)$, for $W$ use $(.03984,.12351)$.
The outputs are increasing and
\begin{equation}\label{eq:apool}
 w=r+\beta(q-r),\qquad v=p+q-r+\alpha(1-p-q+r).
\end{equation}

\subsection{One high promise or two of opposite polarity}

Use $J\lor T_a$ on the high side, of mean $t=p+a(1-p)$ for
$p=\E J$. For simple promises use the table value of $t$, with
$a=(t-p)/(1-p)$. For $A$ take $a=.57164$ and for $W$ take $a=.5$.
All have $a\ge.5$. Only for a simple degree-one high against $F$
replace $t$ by $.742$, still giving $a\ge.375$.

\begin{itemize}
\item Against $F$ use $T_{.375}$ for the fresh input. The high bit
is at least this input and the mean booking is $(d+1)t-.375$.
\item Against $\lo$ use the ordered pair $(T_{.25},T_{.625})$.
The mean booking is $(d+1)t+.625-2(.25)$. Include the partner
of bias $.625$ in the new pool.
\item Against a low promise of degree $j$ with physical bound $J'$
use $J'\land T_{1-a'}$, where $a',t'$ are its reflected high
parameters. Since $1-a'\le a$ this bit is at most the assigned high.
The mean booking is $(d+1)t+(j+1)t'-1$ and the two pool credits
are $h(t),h(t')$.
\end{itemize}

\subsection{Transfers and promotions}

We sometimes augment a bit of known mean $b$ to mean $v\ge b$ by
taking its OR with an independent threshold of bias $(v-b)/(1-b)$.
At $b=1$ leave the bit unchanged. Here known means for augmentation
are always computed from simple guards alone under the nominal law.

\head{High simple promise with $\hi$.}
Give $u$ the bit $J$ specified at the transfer in
Section~\ref{sec:plan}. The partner becomes a low $H$ with $l\le J$.
For degree one the new high $C$ has guard $J$ dominating the old
guard. Set the old high to the later choice $z\ge J$ of this $C$.
The minimum is $J$ and the booking is
\[
            z-J+z+(J-l)-2z-(1-l)=-1.
\]
For $C$ or $K$ take the OR of the old guard and $J$, augmented
to the table value $t$, as the old high. This is possible since
the union has probability at most $p+s-ps\le t$ by
\eqref{eq:assoc}. The gate settles both outputs, and
$\E\book=(d+1)t-1$.

\head{Creating $W$.}
When $A$ with guard $Y$ meets $\hi$, choose $J=u$ as above and
retain the partner as a low $H$. When $A$ meets a simple high
of degree one, choose for that high a bit $J$ of probability $s$
dominating its guard. For $H$ use its base OR a new $.066$ bit.
For $T,R$ use the guard itself. In either case retain the maximum
as a high $W$ above $Z(J,Y)$ from \eqref{eq:lift}, and settle
the minimum at $J$. Any later choice $z\ge Z(J,Y)$ can serve as
the input of $A$. The booking is $-1$ with a pair and
$z-J+z+J-2z=0$ with a simple promise.
If $p=\E Y$, the new guard has mean $x=s+gp$.
Formula \eqref{eq:priceW} gives both
\begin{align*}
 Q(x)+h(s)+\cred_H-1&\ge G(p)+2V,\\
 Q(x)+h(s)&\ge G(p)+\max\{\cred_H,\cred_T,\cred_R\}.
\end{align*}

\head{Settling $W$ with $\hi$ or a high of type $H,T,R,C$.}
Take $J$ as in the preceding paragraph, retaining the low $H$
if appropriate. For $C$ augment its guard to $.600$. It does not
meet another $C$, so the resulting $J$ is an OR of independent
bits. Use $Z(J,Y)$ for the input of $W$, where $Y$ is now its
guard, of probability $x$. For $p=\E J$, the output probabilities
are $p$ and $v=x+p(1-x)$. The mean booking is $3v-1$ with a pair
and $3v+(j-1)p$ with a simple high of degree $j$.
Only $x\in[s,1]$ is needed at this settlement. Pointwise dominance
of the earlier $J$ at birth gives this lower bound whenever its
designated coordinates have nominal laws.

\subsection{Two simple highs}

For degrees $d>j$ give the lower-degree input its guard of bias $q$.
For the higher degree take the union of both guards, augmented to
\[
       v=\max(v_0,p+q-pq),\qquad
       v_0=.832\ (d=2),\quad v_0=.898\ (d=3),
\]
where $p$ is the higher-degree guard bias. This suffices by
\eqref{eq:assoc}. The mean booking is $(d+1)v+(j-1)q$.

At equal degrees let $A_0,B_0$ be the AND and OR of the two guards.
Ordered output bits $a\le b$ are realizable precisely when
$A_0\le a$ and $B_0\le b$. Give the larger to a sole forced
input, and otherwise either ordering works. This applies also when
$b$ is any later completion above a guard dominating $B_0$.
A retained maximum of degree $d+1$ gives booking
$b-a+d(a+b)-(d+1)b=(d-1)a$.

For $d=1$, outside a cut there is a common base. If at least one
type is $H$, settle the smaller output at the base, which dominates
$A_0$. Otherwise settle it at the new guard of $C$, used by both
inputs. The maximum remains a $C$ above that guard, which dominates
$B_0$ in either case. Thus $w=.5$ or $s$ respectively.

For two $C$'s the smaller mean is $w=.627$ and the maximum remains
$K$ with guard mean $v=.750$. For two $K$'s settle both with
$w=\max(.742,r)$, $v=\max(.898,1.50-r)$, where
$r=\E A_0$. The mean booking in this last case is $4v+2w$.

To realize the specified marginals put $b_0=\E B_0$. In both cases
$r\le w\le v$ and $b_0\le v$ by the guard design. For the larger
bit or its guard use $B_0\lor D_0$, with $D_0$ the independent
augmentation to $v$. If $w\le b_0$ take the smaller bit to be
$A_0\lor(B_0\land T_{(w-r)/(b_0-r)})$, using $A_0$ at $b_0=r$.
If $w>b_0$ use $B_0\lor(D_0\land T_{(w-b_0)/(v-b_0)})$.
Here the fresh threshold for the smaller bit is independent of
$D_0$. In the second case the probability added to $b_0$ is
$(v-b_0)(w-b_0)/(v-b_0)=w-b_0$. In the first case it is the
mass $r$ that is augmented to $w$. These bits are increasing and
satisfy the required order and means.

\subsection{Remaining high pairs}

For the six remaining cases use the order of types in the table.
The two guard bits have probabilities $p,q$ and joint probability $r$. Conditional on them
choose ordered outputs on a single fresh coordinate.
\[
\begin{array}{@{}lcccc@{}}
 \toprule
 \text{Guards}&00&10&01&11\\ \midrule
 \text{Outputs}&(T_b,T_a)&(T_l,1)&(T_m,1)&(1,1)\\
 \bottomrule
\end{array}
\qquad
\begin{array}{@{}lrrrr@{}}
 \toprule
  \text{Types}&a&b&l&m\\ \midrule
 A,A&.47584&.17573&.41634&.41634\\
 A,C&.430&.141&.639&.318\\
 A,K&.080&.001&.368&.272\\
 W,A&.096&.095&.284&.236\\
 W,W&.093&0&.185&.185\\
 W,K&.190&0&.702&0\\
 \bottomrule
\end{array}
\]
Since $b\le\min(a,l,m)$, the outputs increase with the guards and
are ordered. Give the larger to the higher degree, except that a
sole forced input takes it. At equal degrees either legal assignment
works. Write $d,j$ for the first and second degrees. With
$z=1-p-q+r$ the formulas are
\begin{align}
 w&=r+bz+l(p-r)+m(q-r),\qquad v=1-(1-a)z,\nonumber\\
 \E\book&=(d+1)v+(d-1)w+(j-d)
 \begin{cases}
   w+(1-m)(q-r)& j<d,\\
   v-(1-l)(p-r)& j\ge d .
 \end{cases} \label{eq:joint}
\end{align}
Indeed for unequal degrees the last factor is exactly the probability
of a one on the second input. None of the input assignments in this
paragraph is required to be increasing. Only the outputs are used
in the future. This exhausts the planned contacts.

\section{Exact local inequalities}\label{sec:number}

\begin{lemma}[Finite calculation]\label{le:check}
The polygon specified below has all the properties required in
Section~\ref{sec:ledger}. For every ordinary contact of
Section~\ref{sec:rules}, inequality \eqref{eq:credit} holds under
the local product law.
\end{lemma}

\begin{proof}
We describe the certificate, the reduction of its tests to finite
sets, and the exact computation. The accompanying \file{verify/check.py}
implements these tests. All scales below are integers.

\head{Polygon.}
We adapt the construction of \cite{Tot,Forge}. Start the knot list
with 0. For $k=16,15,\ldots,2$ append the points of
$[2^{-k},2^{1-k})$ at spacing
$2^{-k-\max(5,7-\lfloor(k-2)/4\rfloor)}$ starting at its left end.
Append $1/2$ and reflect the earlier points in reverse order about
$1/2$. This gives 1,987 points with denominator $D_0=2^{23}$.

For reproducibility start at zero heights. At each of 110 steps
use the previous polygon $f$ of integer heights to compute the
new left half, including the center, by
\[
 \left\lfloor 2^{90}p(1-p)\right\rfloor+
 \left\lfloor\frac{\lfloor f(p^2)\rfloor+
                   \lfloor f(2p-p^2)\rfloor}{2}\right\rfloor .
\]
Reflect the result. Divide the final heights by $2^{90}$ and
multiply by $100000/100001$. Generation requires no convergence
claim. On these exact final data check endpoints, symmetry, decreasing
slopes, the slope bound 64 and the lower slope bound $-2$ up to $.71$.

For \eqref{eq:pool} at fixed $p,q$ the slack is concave in $r$.
At $r=\min(p,q)$ the two prices cancel the starting prices.
At $r=pq$ the slack on each knot rectangle is concave separately
in $p$ and $q$, since the two output probabilities are separately
affine and the subtracted prices are affine. Thus it suffices to
test knot pairs. Exchange and simultaneous complementation allow
$p\le q\le1-p$.

\head{Individual slacks.}
In each case subtract the old credits from the booking plus the
new credits. For example the two-pair birth, contact of two $H$'s
and contact of two $C$'s require, respectively,
\[
 \begin{aligned}
 2\cred_H+\cred_C+h(g)-2&\ge4V,\\
 \cred_C+h(.5)&\ge2\cred_H,\\
 \cred_K+h(.627)+.627&\ge2\cred_C.
 \end{aligned}
\]
At creation of a new $W$,
\eqref{eq:priceW} gives the inequalities directly.
For all simple contacts with no variable marginal use the stated
values, except that at a $K,K$ meeting one must also test the
joint probability. Split its interval \eqref{eq:assoc} at $.742$
and $1.50-.898$. On each piece $w,v$ are affine and the slack
is concave.

Use the union of the knots of $h$ and $\sigma$ as the price grid
for $G$. For $Q$ on $[s,1]$ take its image under $p\mapsto s+gp$.
For $D$ take the 14 displayed knots. The following reductions specify
the remaining tests.
\begin{enumerate}
\item In one variable take all knots of subtracted prices. At creation
of $X$ include $p=i/13$ for $0\le i\le13$ so that $D(.45+.13p)$
is affine between successive test points. In \eqref{eq:pT},
\eqref{eq:simplepool} and \eqref{eq:joint} with one fixed bias, use
both endpoints of \eqref{eq:assoc} by concavity in $r$. Include the
fixed bias for the bend in the minimum endpoint. On each interval
the slack is concave. For two opposite promises, minimize the two
terms $(d+1)t+h(t)-\cred$ separately and subtract one.
\item For two variable biases in \eqref{eq:apool} or \eqref{eq:joint},
again take $r=pq,\min(p,q)$. At the product endpoint use separate
concavity on each price rectangle. At the minimum endpoint divide
each rectangle by $p=q$. The slack is concave on each resulting
polygon, so test all corners and all intersections of either axis
grid with the diagonal in the common domain. This also covers
different grids. Exploit symmetry for $A,A$ and $W,W$.
\item For \eqref{eq:x} take $r=xq,\min(x,q)$ and independently
$\delta=0,.0325$. At fixed $x,q$ this suffices by joint concavity
in $r,\delta$. The enlarged region still gives arguments of $h$
in $[0,1]$, since $r\le w\le q$ and
$x-.520\cdot.0325\le v\le x+q-xq$.
At $r=xq$ use separate concavity. At $r=\min(x,q)$ first fix $x$
and go to $q$-grid endpoints or $q=x$. On a $q$-grid line use
the same argument in $x$. On the diagonal $r=x=q$ we have $w=q$,
so the two $h(q)$ terms cancel. The nonlinear contribution remaining is
\[
       h(v)+2v,\qquad v=x+.520(x-x^2-\delta).
\]
This is concave in $x$ because $v$ is concave,
$v\le .58+.520\cdot.58\cdot.42<.71$, and $h(v)+2v$ is concave
and nondecreasing there. Include intersections with both grids.
\end{enumerate}

\head{Arithmetic.}
The height denominator in the polygon test is
$Y_0=2^{90}D_0^2\cdot100001$. Every adjacent horizontal difference
in $1/D_0$ units divides $D_0$. The extra factor $D_0^2$ in the
numerators of the final heights makes the divisions in the test at
products of knots exact. For the remaining checks take the horizontal
and credit denominators
\[
 N_0=3(130000D_0)^2\,10^{13}\,467^2\,533^2,
                   \qquad N_0Y_0\,10^7 .
\]
The program checks divisibility in the interpolation slopes,
products and bias divisions. The response identities use rational
fractions. The comparisons use no floating point. Some minimum
slacks, rounded down in units of $10^{-9}$, are as follows.
\begin{center}
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Contact & Units & Contact & Units\\
\midrule
$\lo$, pool leaving $T$ & 105015 & $K$, pool & 54064\\
$H$, pool & 45015 & $A,H$ leaving $W$ & 0\\
$H,\hi$ & 115084 & $W,C$ & 837827\\
$C,C$ & 47374 & $W$, pool & 734500\\
\bottomrule
\end{tabular}
\end{center}
Every test is nonnegative. The equality in the table is forced by
\eqref{eq:priceW}. With $k$ polygon knots the tests take
$O(k^2\log k)$ integer operations and $O(k)$ stored integers, at
the displayed fixed precision. The count follows by binary search
for the interval at each of $O(k^2)$ argument pairs. All these
calculations are independent of $n$.
\end{proof}

\section{Concentration by changing the product law}\label{sec:conc}

For completeness we give the concentration step of the deferred
output method~\cite{Tot}. The number of coordinates need not be
bounded in terms of $n$.

\begin{lemma}\label{le:conc}
Let $f$ take values in $[0,1]$ and be increasing on a finite product
of finite ordered alphabets. Suppose every atom of every coordinate
has mass at least $\gamma>0$. For sufficiently large $n$, there is
a product law obtained by moving a common mass
$0\le t\le\eps=(\ln n)^{-1/3}$ from first to last on each
nonsingleton coordinate and pinning at most $\sqrt n$ coordinates
to their last atoms, under which $\Var f=O_\gamma(\eps^2)$.
\end{lemma}

\begin{proof}
Drop singleton coordinates. Take $\eps<\gamma/2$ and write $f_A$
for the function with coordinates in $A$ fixed at their maxima.
Use the shifted, unpinned law in
\[
             F(t)=\max_A\{\E_t f_A-|A|/\sqrt n\}.
\]
This is a nondecreasing maximum of finitely many polynomials with
values of the maximum in $[0,1]$. It is piecewise polynomial, hence
there is an interior differentiability point with $F'(t)\le1/\eps$.
Choose an active $A$ there. Its polynomial has this derivative and
$|A|\le\sqrt n$. Write $g=f_A$ on the remaining coordinates. Let
$I_i$ be the expectation of its range in coordinate $i$, the difference
between its values at the largest and smallest settings. Termwise
differentiation of the product measure gives
\[
 \sum_i I_i=F'(t)\le\eps^{-1},\qquad
              I_i\le2/(\gamma\sqrt n).
\]
Indeed pinning $i$ would increase the expectation by at least
$\gamma I_i/2$ and by at most $1/\sqrt n$ by maximality.

Write $E_i$ for averaging over one remaining coordinate,
$D_i=1-E_i$ and $\mathcal T=\prod_i(E_i+\rho D_i)$, where
$L_0=\sqrt{2/\gamma}$ and $\rho=1/(4L_0)$. We claim
$\|\mathcal T u\|_4\le\|u\|_2$. In one coordinate write $u=a+b$,
where $a$ is the mean, $\E b=0$ and $\E b^2=z^2$. The atom bound
gives $|b|\le L_0z$. Expanding $\E(a+\rho b)^4$ and using
$2|a|z^3\le a^2z^2+z^4$ gives the upper bound
\[
 a^4+(6\rho^2+2L_0\rho^3)a^2z^2+
        (2L_0\rho^3+L_0^2\rho^4)z^4\le(a^2+z^2)^2.
\]
For the product, apply the estimate in one variable $x$ for each
fixed setting of the others $y$. Then use
$\|u\|_{L_y^4 L_x^2}\le\|u\|_{L_x^2 L_y^4}$, the triangle inequality
in $L_y^2$ for the $x$-average of $|u|^2$, and induct on $y$.
Self-adjointness and duality give
$\|\mathcal T u\|_2\le\|u\|_{4/3}$.

Expand $g=\prod_i(E_i+D_i)g$. The terms are orthogonal, as in a
coordinate belonging to just one of two index sets one factor has
mean zero and the other is constant. The constant term is $\E g$.
On a term with $k$ occurrences of $D_i$, the operator $\mathcal T$
acts by $\rho^k$. Also $\E|D_i g|^r\le I_i$ for $r\ge1$ since the
absolute value is bounded by the range and by one. Thus for integer
$d\ge1$ the degrees $1$ through $d$ and the degrees above $d$ give
\begin{align*}
 \Var g
 &\le \rho^{-2d}\sum_i\|\mathcal T D_i g\|_2^2
                  +d^{-1}\sum_i\|D_i g\|_2^2\\
 &\le \rho^{-2d}\sum_i I_i^{3/2}+d^{-1}\sum_i I_i\\
 &\le \bigl(\rho^{-2d}\sqrt{\max_i I_i}+d^{-1}\bigr)\eps^{-1}.
\end{align*}
The first line counts each degree-$k$ term $k$ times in the relevant
sum. If no coordinate remains, the variance is zero. Otherwise use
$d=\lfloor\ln n/(16\ln(1/\rho))\rfloor$. The two terms in parentheses
are $O_\gamma(n^{-1/8})$ and $O_\gamma(1/\ln n)$, proving the claim.
\end{proof}

\section{One law and one input}\label{sec:assemble}

\begin{proof}[Proof of Theorem~\ref{th:pass}]
At termination choose every remaining promise at its guard, every
remaining pair at $(0,1)$ and every untouched wire at zero. These
terminal bits are increasing. For each seed vector $\omega$ choose
a realizing input $x(\omega)$ by Lemma~\ref{le:ext}. In particular
the terminal bits are sorted for \emph{every} $\omega$. Let $Z$
be their sum.

At most two terminal wires were unresolved. Indeed each high promise
and each upper pair member has a path from an original input taking
only maximum exits, and dually for lows. This holds by induction
through the table in Section~\ref{sec:plan}. A fresh wire witnesses
both paths when two $A$'s are born. A retained high inherits a high
path and a retained partner keeps its own path. A maximum-only path
must end at the last output, as witnessed by a single one at its
source. A minimum-only path must end at the first output by a single
zero. A fresh wire has both paths. This proves the count, also with
arbitrary fixed permutations.

\head{Choice of law.}
The functions just constructed use finite alphabets from a fixed
list independent of the sorter. For the base and link bits this is
explicit. Augmentations using known means involve boundedly many
designated bits with a finite list of biases and possible coincidences.
The responses read a Boolean table on a bounded set of designated
coordinates. Their values, and those of the private average in
\eqref{eq:x}, belong to finite sets even if the evaluations use an
unbounded history on other coordinates. The arbitrary marginal
probabilities used for pricing are never requested as threshold
parameters. Thus one can refine the thresholds on each fresh
coordinate into a finite ordered alphabet, dropping zero-length
intervals. This gives a fixed positive lower bound on atom masses.
For a reflected rule the nominal threshold segments are taken in
the reversed order.

Apply Lemma~\ref{le:conc} to $Z/n$. Under the resulting common
product law $\nu$,
\[
                   \Var_\nu Z=O(n^2(\ln n)^{-2/3}).
\]
All bit functions, including the evaluations on counterfactual
coordinate settings with their \emph{nominal} weights, are unchanged.
Use $\nu$ at every boundary to price the pool, $A$, the older bit
stored in $X$, and the guard of $W$ using \eqref{eq:priceW}.
Simple credits remain fixed.

\head{Local comparisons of laws.}
At one ordinary gate restore to nominal distribution each of its
fresh randomizations and the designated coordinates of all simple
or conditional promises consumed or created there. Include all
other designated bits actually used, such as the auxiliary $J$ in
a promotion. At the use of a $W$, include also the designated bits
of the $J$ from its creation. This suffices by $Z(J,Y)\ge J$ in
\eqref{eq:lift}. Take the union of these sets when both sides require
restorations. Under this auxiliary law every calculation in
Section~\ref{sec:rules} is valid. A private coordinate of $X$ is
still independent of its older bit. A base can affect either wire,
but the response identities hold at every outside setting. The
auxiliary law may change the probabilities of other bits in the
rule, which were arbitrary to begin with.

The local test \eqref{eq:credit} uses the auxiliary marginals for
both old and new credits. Couple this law to $\nu$ keeping all
other coordinates identical. A restored unpinned coordinate can
be coupled with mismatch probability at most $t$ by moving back
the shifted mass. Use the bound one on a restored pin. On agreement
of the coordinates the bookings and observed bits agree pointwise.
Bookings are uniformly bounded and the variable prices are fixed
Lipschitz functions of probabilities. Therefore the loss under
$\nu$ is at most a constant times the sum of these mismatch bounds.

\head{Counting the losses.}
A pool comparison uses \eqref{eq:pool} under $\nu$ directly. Internal
pair routing is also free of loss. There are $O(n)$ other events.
At most $n$ touch a fresh wire and at most $n/2$ consume pairs,
with boundedly many new promises at each event. Every other event
of interest decreases the number of promises by at least one.

Each restoration set has bounded size. A piece contains at most
$2L$ occurrences of $H,T,R$, each with at most two endpoints.
A bounded number of $C$'s per endpoint can use its base directly.
Each can link to at most one other $C$ in \eqref{eq:links}, using
only the bases, and each $C$ can pass those bits to at most one
$K$. Conversely only boundedly many degree-one occurrences at the
birth of each such $C$ use its guard. A $W$ can require a further
restoration once, when it settles. Consequently a base is restored
at $O(L)$ events. All other designated bits have bounded multiplicity.
Indirect appearances through arbitrary older bits incur no restoration.
With at most $\sqrt n$ pins, total loss including the exceptional
contacts is $O(nt+L\sqrt n+n/L)$.

\head{Terminal credits.}
Sum \eqref{eq:credit} with these errors under $\nu$. Every internal
credit cancels. The unbooked amounts at termination are nonnegative
and the at most two unresolved wires cost $O(1)$ in terminal credit.
By Lemma~\ref{le:ext}, writing $p_i$ for the output probabilities,
\[
 \E_\nu c(N,x(\omega))\ge Vn-O(nt+L\sqrt n+n/L+1)
                                      -\sum_i h(p_i).
\]
Since $h(p)\le64\min(p,1-p)\le128p(1-p)$, two independent copies of
the sorted output with weights $Z,Z'$ give
\[
 \sum_i h(p_i)\le64\sum_i2p_i(1-p_i)
           =64\E_\nu|Z-Z'|\le64\sqrt{2\Var_\nu Z}.
\]
The equality uses the fact that two sorted words disagree on exactly
the difference of their weights in absolute value. This proves the
required mean estimate with $L=\lceil1+\ln n\rceil$. A single input
attains at least that mean. Enlarging the absolute constant covers
all smaller widths.
\end{proof}

\clearpage
\section{Reproduction and scope}
\subsection{The finite inequalities}

From the project directory run
\begin{center}
\file{python3 -I -S verify/check.py}
\end{center}
with Python 3.9 or later. The program's only data file is
\file{cert/responses.txt}. The final line should read
\file{OK at V = 7113/5000}. The verifier checks the finite part of
Lemma~\ref{le:response} and Lemma~\ref{le:check}. The argument from
these inequalities to a single input and to every width is given
above. The constants in the error terms are not intended to give
useful bounds at small widths. No optimality statement is made.

\subsection{The formal size bound}\label{sec:lean}

The Lean 4.37.0 development in \file{lean/} proves the linear-remainder
claim of Theorem~\ref{th:main} and the large-width consequence of
Theorem~\ref{th:pass}. The statements in \file{Challenge.lean}
are independent of the proof in \file{Coord/Bound.lean}. A list may
use either orientation and may even include charged identities.
For binary correctness the two proved statements are
\begin{align*}
 &\exists C\in\mathbb N\quad\forall n,m,\ N\text{ sorting }n
 \quad 2^m\le n\ \Longrightarrow\ 569mn\le400|N|+Cn,\\
 &\exists n_0\in\mathbb N\quad\forall n\ge n_0,\ N\text{ sorting }n
 \quad\exists x\in\bits^n\quad 569n\le400c(N,x).
\end{align*}
Taking $m=\lfloor\lgx n\rfloor$ costs at most $569n/400$ additional
error in the first bound. The second statement requires a single
realized input, which can depend on $N$.

Here are the main differences between the two proofs. To fit the
fixed margin $V-569/400$, Lean uses groups of capacity $10^{11}$
after contracting common births, a uniform alphabet of
$467\cdot10^{20}$ atoms, and variable thresholds rounded down with
an error of less than one atom. It uses a rational grid of tilts in
the pinning argument. For the local numerical bounds the proof
includes its own polygon and finite subdivisions in Lean source.
Their interpolation proofs and comparisons are checked by the
kernel. The Python verification is independent of this build.

The proof of \file{Coordinated.funded} brings these steps together.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Modules in \file{Coord/} & Role\\
\midrule
\file{Reach, Track, Scan} & One input for every simultaneous completion\\
\file{Pieces, Orders, Supply} & Bounded sharing and access to fresh bits\\
\file{Guard, Conditional} & Dependence on previously used coordinates\\
\file{Pool, Cells, LocalTests} & Local arithmetic and interpolation\\
\file{Budget, Terminal} & Total loss and the final boundary\\
\bottomrule
\end{tabular}
\end{center}
The resulting theorem constructs one family
$x(\omega)$ with increasing output bits, valid for every allowed
change of law. With $b$ pins and $0\le t\le10^{-28}$ the family
satisfies
\[
 Vn\le\E c(N,x(\omega))+\sum_i128p_i(1-p_i)+
 \frac{n}{50000}+10^{14}nt+10^{24}b+10^9 .
\]
\newpage
The threshold in \file{Coord/Reduction.lean} makes the output
term at most $10^{-6}n$ for the selected law, with the tilt term and
the last two terms together bounded by $4\cdot10^{-7}n$.
The total loss is strictly below $n/10000$. The proof selects an
input and uses pruning of the two equal-bit classes recursively.
The refinement with coefficient $1.42260$ and a larger remainder
uses the varying parameters in this paper and is outside these
formal statements.

From \file{lean/} run {\small\texttt{bash verify.sh -{}-fresh}} for the proof
build, axiom check and kernel replay. The proof uses only the
standard axioms \file{propext}, \file{Classical.choice} and
\file{Quot.sound}. The model, pruning, spline machinery, estimates
on finite product spaces and parts of the reduction adapt the
formalization in~\cite{Code}.

\end{document}